\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\Ac}{\mathcal A}

\newcommand{\Sc}{\mathcal S}

\newcommand{\spn}{\operatorname{span}}

\newcommand{\tr}{\mathrm T}
\newcommand{\dd}{\mathrm d}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ee}{\mathrm e}
\hypersetup{pdftitle={Counting representable matroids},pdfauthor={Zirun Nie}}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Counting representable matroids\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 18 December 2026
\end{center}
\noindent\textbf{Abstract.}
There are $2^{n^3/4-\Theta(n^2\log n)}$ representable matroids on a
labelled $n$-element set. The same estimate holds over the reals
and over every algebraically closed field. This gives the leading term
predicted by Nelson. We determine the logarithm of the count up to a
factor $1+o(1)$ uniformly in the rank. The main step is to prescribe
zeros among exponentially many maximal minors. At a common zero we
can find many large independent families of differentials, but their
spans may contain further differentials. We use $O(\log n)$ auxiliary
columns to separate each chosen family from all the remaining tests.
In fixed rank $s\ge 3$ a recursive construction gives the sharper
estimate $(s-1)^2 n\log_2 n+O_s(n)$ for the logarithm over every
infinite field.

\section{Enumeration of representable matroids by nonbases}\label{sec:main}

A rank-$r$ matrix with $n$ labelled columns defines a matroid on
$[n]=\{1,\ldots,n\}$ by recording which $r$-sets of columns are
bases. The remaining $r$-sets are its nonbases. Let $R_K(n,r)$ count the
different records obtainable over a field $K$, and let $R(n,r)$ count
their union over all fields. A record is counted once, however many
fields realize it. Write $R_K(n)$ and $R(n)$ for the sums over the
ranks. All logarithms are to base two unless indicated otherwise.

Nelson \cite[Theorem 1.1]{nelson} proved that $R(n)\le 2^{n^3/4}$ for
$n\ge 12$. In explaining the argument he predicted that the constant
$1/4$ is sharp \cite{post}. The difficulty in reversing the estimate
comes out particularly well in his more precise conjecture. Take $n$
even and $r=n/2$. The usual parameter count, allowing for changes of row
basis and column scalings, leaves $(r-1)^2$ parameters. Could one choose
$(r-1)^2-1$ of the $\binom nr$ determinants and make precisely these
determinants vanish? If nearly every such choice worked, the binary
logarithm of the count would be at least
\[
 \log\binom{\binom nr}{(r-1)^2-1}
   =\frac{n^3}{4}-\frac58 n^2\log n+O(n^2).
\]
Nelson's Conjecture 4.1 predicts asymptotic equivalence of the count
itself with this binomial coefficient for even $n$, with two central
ranks contributing for odd $n$.

We obtain the leading term by prescribing vanishing on a carefully
chosen list of minors. At the middle rank we will build a list of
$2^{n-O(\log n)}$ tests, make $n^2/4-O(n\log n)$ of them vanish
and keep the remaining tests nonzero. The other minors may vanish or remain nonzero. This freedom lets us impose the equations at
a single matrix and use their first derivatives to distinguish the
resulting matroids.

A field is \emph{large} if each irreducible curve over it with a
smooth rational point has infinitely many rational points
\cite{pop}. Examples include $\R$, algebraically closed fields of
every characteristic, $p$-adic fields and Laurent series fields.
The proof over $\R$ needs only the implicit function theorem for the
passage from the first derivatives to the equations.

\begin{theorem}\label{th:total}
There is an absolute constant $C$ such that, for every large field
$K$ and every sufficiently large $n$,
\begin{align*}
 \frac{n^3}{4}-C n^2\log n
 &\le \log R_K(n,\lfloor n/2\rfloor) \le \log R_K(n)\\
 &\le \log R(n)
 \le \frac{n^3}{4}-\frac38n^2\log n+O(n^2).
\end{align*}
The same bounds hold over finite fields of order at least
$n^{5\lfloor n^2/4\rfloor}$.
\end{theorem}

The gap in the coefficient of $n^2\log n$ remains. We also leave open
the typical number of nonbases and concentration on the central rank
or ranks in \cite[Conjecture 4.1]{nelson}.

To state the result at a specified rank put
\begin{equation}\label{eq:defs}
 s=\min(r,n-r),\qquad N=\binom ns,\qquad
 D=(s-1)(n-s),\qquad L=\log(N/n).
\end{equation}
Duality allows us to work at rank $s$. Indeed, the coordinate
projection of a row space onto a basis of columns is bijective
exactly when its orthogonal complement projects bijectively onto
the complementary coordinates. This follows at once by writing
the two generator matrices in the forms $[I\ B]$ and $[-B^\tr\ I]$.

\begin{theorem}\label{th:rank}
Uniformly for $2\le s\le n/2$, and for $K$ large or finite of order
at least $n^{5s(n-s)}$,
\begin{equation}\label{eq:uniform}
 DL\left(1-O\left(\frac{\log\log n}{\log n}\right)\right)
 \le \log R_K(n,r)\le \log R(n,r)\le DL+O(D).
\end{equation}
For $s\ge C_0\log n$ the lower bound can be taken to be
\begin{equation}\label{eq:dense}
 DL-O\big(ns\log n\log(n/s)\big).
\end{equation}
The constants are absolute.
\end{theorem}

For small ranks the following bound is useful even for fields such as
$\Q$. A matroid is simple if it has no loops and no parallel pairs.
In a representation this means that the columns define distinct
projective points.

\begin{theorem}\label{th:small}
For $3\le s\le n/2$, put $k=(s-1)^2$. Over every infinite field $K$,
and over finite fields of order at least $n^{3s^2}$,
\[
 \log R_K(n,s)\ \ge\ k n\big(\log n-4\log(4k)\big).
\]
The lower bound holds for simple matroids alone. In particular, for
each fixed $s\ge 3$ and $K$ as above,
\[
 \log R_K(n,s)=(s-1)^2 n\log n+O_s(n).
\]
\end{theorem}

Alon's lower bound \cite[pp.~66--67, (3.1)]{alon} for rational
matroids already gives the leading constant $(s-1)^2$ for fixed
$s$, with a loss of order $n\log\log n$. He starts with about
$n/\log n$ points in general position and uses intersections of
hyperplanes through them to specify the other points. We allow the
starting points to carry arbitrary smaller simple matroids. An
intersection uses just one point from each of several disjoint
blocks. Thus each block may be used again for the same construction.
This removes the $\log\log n$ loss and makes the argument uniform
far enough to meet \eqref{eq:dense}.

\subsection*{The obstruction in six vectors}
Here is the small dependence that motivates the main construction.
Take four distinct scalars $t_1,\ldots,t_4$. For $i<j$ write
\[
 P_{ij}(X)=(X-t_i)(X-t_j),\qquad
 x_{ij}=e_*-\frac{e_i-e_j}{t_i-t_j}.
\]
Think of $g_{ij}=P_{ij}x_{ij}^{\tr}$ as a row of five polynomials,
or as a $3$ by $5$ matrix of their coefficients. We will meet just
such matrices as projections of normalized differentials of minors.

Any five of the six matrices are independent. For example, omit
$g_{34}$ and keep $g_{12}$ and the four ways to exchange one of
$1,2$ for one of $3,4$. In column $3$, evaluation at $t_1$ kills
everything except $g_{23}$. The four choices of column and
evaluation isolate all four exchanges. The remaining $g_{12}$ is
nonzero. Yet for $w_i=1/\prod_{j\ne i}(t_i-t_j)$ we have
\begin{equation}\label{eq:six}
 \sum_{i<j} w_i w_j(t_i-t_j)^2 g_{ij}=0 .
\end{equation}
Indeed, column $i$ of the sum is
$-w_i(X-t_i)\sum_j w_j(t_i-t_j)(X-t_j)$.
The inner sum is the cubic coefficient in the interpolation at the
four knots of a polynomial in $t_j$ of degree at most two.
The last column also vanishes since it is the negative of the
$t_i$-weighted sum of the first four.

Thus a direction annihilating any five also annihilates the sixth.
Independence solves only half of the linear problem. We need to
exclude the remaining vectors from the span, and to do this for
many independent families at once. We will give each possible
choice several completions. The completions agree in the coordinates
that detected the exchanges. In a second set of coordinates they
encode distinct vectors. The key estimate will depend on the dimension
of the span of the active $x$'s in a relation, even when the relation
has many more terms than this dimension.

\section{The upper bound over all fields}\label{sec:upper}

We first record the upper bound with the normalization needed for small
ranks. We use the support-product argument of Nelson
\cite[Theorem 2.1]{nelson}, extending the zero-pattern method of
Rónyai, Babai and Ganapathy \cite{rbg}. Normalizing each column
separately saves a factor in the leading constant at fixed rank.

\begin{proposition}\label{prop:upper}
For $2\le s\le n/2$ we have $\log R(n,s)\le DL+O(D)$.
\end{proposition}
\begin{proof}
Choose $s$ basis columns, in increasing order of their labels, and
take them to the identity. For each remaining nonzero column choose
a coordinate and scale it to one. Give zero columns their own symbol.
This uses at most $N(s+1)^{n-s}$ charts. In each, the maximal minors
are $N$ integral polynomials $f_i$ in at most $D$ variables, of degree
at most $s$ and coefficient $\ell^1$-norm at most $s!$.

Fix a chart and let $\Sc$ consist of all supports
$\{i:f_i(x)\ne 0\}$ realized in any field. Put $H=\abs{\Sc}$ and
$p_S=\prod_{i\in S} f_i$ for $S\in\Sc$. The $2^H$ subset sums of
the $p_S$ are distinct in the integral polynomial ring. Indeed,
if two were equal, cancel the common terms and choose a support $S$
of smallest cardinality among the remaining terms. Evaluate in a
field and at a point realizing $S$. The term $p_S$ survives and
every other term has a vanishing factor. This is a contradiction
even in characteristic two.

Each sum has at most $T=\binom{D+sN}{D}$ available monomials.
Its coefficients have absolute value at most $H(s!)^N$. Therefore,
using $H\le 2^N$,
\[
 2^H\le \big(1+2H(s!)^N\big)^T,\qquad
 H\le T\big(2+N+N\log(s!)\big).
\]
The logarithms of the chart count and of the factor multiplying $T$
are $O(D)$, since $\log N\le n$ and $\log(s+1)=O(s-1)$.
Finally $D\ge sn/4$ and $N\ge n$ give
\[
 \log T\le D\log\big(\ee(1+sN/D)\big)\le DL+O(D).
 \qedhere
\]
\end{proof}

At central ranks this recovers the upper estimate observed after
\cite[Theorem 3.1]{nelson}. At fixed rank the change from $s(n-s)$
to $(s-1)(n-s)$ variables brings the upper bound down to
$(s-1)^2 n\log n+O_s(n)$.

\section{From linear conditions to minors}\label{sec:lift}

Let $f_1,\ldots,f_M$ be polynomials on an affine space $V$ over $K$
vanishing at a common point $P$. A set $J$ of indices will be called
\emph{isolated at $P$} if the differentials $\dd f_j(P)$ for $j\in J$
are independent and
\begin{equation}\label{eq:isol}
 \dd f_i(P)\notin\spn\{\dd f_j(P):j\in J\}\qquad(i\notin J).
\end{equation}
The term refers to the list of polynomials. There may be many solutions
of the chosen equations.

\begin{lemma}\label{lem:lift}
Suppose $J$ is isolated at $P$, $d=\abs J<M$, and the degrees are at
most $s$. If $K$ is large, there exists $Y\in V(K)$ such that
\[
                    f_i(Y)=0\quad\Longleftrightarrow\quad i\in J.
\]
The conclusion holds over $\F_q$ as well if, with $\Delta=s^d$,
\begin{equation}\label{eq:q}
 q>\max\{M,4\Delta^4,2(1+sM)\Delta\}.
\end{equation}
\end{lemma}
\begin{proof}
The linear map $v\mapsto(\dd f_j(P)v)_{j\in J}$ is onto. Its kernel
$U$ is annihilated precisely by the span in \eqref{eq:isol}. Thus the
other differentials cut proper hyperplanes in $U$. Choose $v\in U$
on none of them. This is possible over an infinite field, and over
$\F_q$ the union occupies at most $(M-d)/q$ of $U$.

Choose vectors $v_1,\ldots,v_d$ mapping to the coordinate vectors,
and restrict the equations $f_j=0$, $j\in J$, to
\[
             P+t v+\sum_{a=1}^d y_a v_a .
\]
The Jacobian in $y$ at zero is the identity. Over $\R$ one can
solve for $y(t)$ near zero with $y'(0)=0$. Every remaining polynomial
has a simple zero on the resulting arc, so small nonzero $t$ work.

Over an arbitrary field the Jacobian criterion gives a smooth point
of dimension one at the origin. Take the reduced irreducible
component through that point. Its tangent is the $t$-axis, so none
of the remaining polynomials vanishes identically on this curve.
Each cuts out only finitely many points. This proves the assertion
for large fields.

For the finite field assertion work first over $\overline{\F}_q$.
There is a unique irreducible component through the smooth point.
Frobenius fixes it, so its projective closure $C$ is defined over
$\F_q$ and geometrically integral. By Bézout its degree $\delta$
is at most $\Delta$ \cite[Theorem 1.1]{br}. On its smooth projective
normalization the genus satisfies $2g\le(\delta-1)(\delta-2)$
\cite[Lemma 8.4]{gl}. The Hasse--Weil bound gives at least
$q+1-\Delta^2\sqrt q$ rational points there. The hyperplane at
infinity and the homogenizations of the other polynomials exclude
at most $(1+sM)\delta$ points on the normalization, since a nonzero
section pulled back from degree $e$ cuts a divisor of degree
$e\delta$. Under \eqref{eq:q} at least one rational point remains.
Its image gives the required simultaneous specialization.
\end{proof}

We will apply the lemma in the space of \emph{all} $s$ by $n$
matrices. A selected minor will be a nonbasis, and an unselected
minor on our list will certify full rank. Two different choices of
$J$ will then give different matroids even if we never determine
what happens to the minors off the list.

\section{Separating a family in two projections}\label{sec:sep}

For this section a \emph{core} is an index $A$ in a finite set
$\Ac$. Each core has $Q$ labels. For example, one can think of
each edge $ij$ in \eqref{eq:six} as a core. The vectors to be
separated are denoted by $w_{A,\lambda}$, $1\le\lambda\le Q$.
For a list of vectors we use the word isolated as in
\eqref{eq:isol}, replacing differentials by the vectors themselves.

\begin{proposition}\label{prop:tag}
Let $w_{A,\lambda}$ belong to a vector space over $K$. Suppose
there are two linear maps with values on these vectors given by
\begin{equation}\label{eq:two}
 w_{A,\lambda}\longmapsto g_A,\qquad
 w_{A,\lambda}\longmapsto z_{A,\lambda}x_A^\tr .
\end{equation}
Here $x_A\in K^p$ is obtained by a fixed linear map from $g_A$,
the $x_A$ have distinct nonempty supports, and for each $A$ the
$Q$ vectors $z_{A,\lambda}\in K^b$ are distinct. If
$g_{A_1},\ldots,g_{A_d}$ are independent and
\[
          Q\ \ge\ 2B^2+B,\qquad B=d(p+1),
\]
then at least $Q^d/2$ label assignments give isolated families
$\{w_{A_i,\lambda_i}:1\le i\le d\}$ in the full list.
\end{proposition}

The important feature is the polynomial dependence on $d,p$.
The list of cores can be exponentially long. No common choice of
encoding $z_{A,\lambda}$ for different cores is required.

\begin{proof}
Choose $\lambda_1,\ldots,\lambda_d$ independently and uniformly.
The first projection gives independence. It also rules out any other
label of a chosen core. Indeed, the only possible coefficients in
its expansion would select just the vector for that same core, and
the second projection would distinguish the two labels.

Consider a new core $A$. We may discard it unless
\[
        g_A=\sum_{i=1}^d c_i g_{A_i},
        \qquad\text{so that}\qquad x_A=\sum_{i=1}^d c_i x_{A_i}.
\]
The coefficients are unique and independent of the labels. Put
$U_A=\spn\{x_{A_i}:c_i\ne0\}$ and $t=\dim U_A$. Then $t\ge 2$,
since nonzero proportional vectors have the same support.
We count the possible $A$ at each $t$ and then estimate the
probability for a single one.

\smallskip
\noindent\emph{Bound on the number of supports.}
The space $U_A$ can be specified by $t$ of the $d$ vectors.
In a fixed $t$-space $U\subset K^p$ there are at most $(p+1)^t$
supports. To see this, take $x\in U$ and restrict the coordinate
forms to $U$. Among the forms vanishing at $x$ choose a basis for
their span. Record the indices of these forms and pad the list to
length $t$ with a blank symbol. From the list one recovers all the
vanishing coordinates, since they are exactly the forms in the
recorded span. It follows that there are at most
$\binom dt(p+1)^t\le B^t$ competing cores at dimension $t$.

\smallskip
\noindent\emph{Bound on the number of failed assignments.}
Fix such an $A$ and one of its labels $\lambda$. For membership
in the proposed span we must have
\begin{equation}\label{eq:decode}
 z_{A,\lambda}x_A^\tr=
     \sum_{i=1}^d c_i z_{A_i,\lambda_i} x_{A_i}^\tr .
\end{equation}
Choose $t$ active indices whose $x_{A_i}$ form a basis of $U_A$.
Expose all other labels. In each row of \eqref{eq:decode} we have
a prescribed linear combination of these basis vectors. The
coefficients are determined. Since the $c_i$ at these indices
are nonzero, this determines all $t$ remaining $z$'s, hence at
most one choice of the remaining labels. Allowing $Q$ choices
for the competitor gives probability at most $Q^{1-t}$.

Summing over dimensions, the chance of any failure is at most
\[
         \sum_{t=2}^d B^t Q^{1-t}
              \le \frac{B^2}{Q-B}\le\frac12 .
\]
For $d=1$ there are no competitors to count.
\end{proof}

The first projection need only exhibit many independent sets. The
following averaging argument will find these without estimating the
rank of an arbitrary subfamily.

\begin{lemma}\label{lem:reg}
Let $\abs{\Ac}=M_0$. Suppose each $I\in\Ac$ has a neighbourhood
$B_I\subseteq\Ac$ of size $d\ge 1$, with $A\in B_I$ exactly when
$I\in B_A$. If the $g_A$ for $A\in B_I$ are independent for each
$I$, there are at least $(M_0/d)^d$ unordered independent
$d$-sets of cores.
\end{lemma}
\begin{proof}
A $u$-dimensional space contains at most $u$ members of each
neighbourhood. Counting incidences with all $M_0$ neighbourhoods
and dividing by $d$ shows that it contains at most $uM_0/d$
members of the list. Thus after $u<d$ independent choices there
are at least $M_0(1-u/d)$ extensions. Multiplying these bounds
and dividing by $d!$ gives the result.
\end{proof}

\section{A matrix with many vanishing minors}\label{sec:construct}

Take positive integers $a<m$ and $b$. We will use
\[
             s=a+b+1,\qquad n=m+2b+1,\qquad
             d=1+a(m-a).
\]
The cores are all $a$-subsets of $[m]$. Our list will contain $Q$
minors for each core. The point of the construction is that all
these minors vanish at the same matrix of rank $s$, and that the
two projections in Proposition~\ref{prop:tag} are obtained just by
retaining entries of the cofactor matrices.

\subsection{Balancing sums}

Choose distinct $t_1,\ldots,t_m\in K$ and distinct
$u_1,\ldots,u_{2b}\in K$. Distinctness is required only within
each list. We need a scalar $c$ and, for each $A\in\binom{[m]}a$,
$Q$ distinct $b$-sets $T(A,\lambda)\subseteq[2b]$ such that
\begin{equation}\label{eq:balance}
             \sum_{i\in A} t_i+\sum_{j\in T(A,\lambda)}u_j=c .
\end{equation}
The same $c$ must work for all $A$ and all $\lambda$.

\begin{lemma}\label{lem:knots}
Let $h\ge1$, $\ell\ge4\lceil\log m\rceil$, $b=\ell+2h$ and
$Q=2^h$. Then \eqref{eq:balance} is possible over every infinite
field and every finite field of order greater than $m^2+16b+4$.
\end{lemma}

\begin{proof}
The first $2\ell$ auxiliary knots are arranged in pairs $(w,w-v)$,
where each difference $v$ is nonzero. Taking all first entries
gives a fixed sum. We choose the $t_i$ and differences so that
any sum of $a$ ordinary knots can be subtracted from this fixed sum
by switching to the second entry in some pairs.

In characteristic zero or characteristic $p>m$ take $t_i=i-1$.
An ordinary sum has an integer representative between $0$ and
$m^2-1$ obtained by adding these integers before passage to the
field. Use as differences the powers of two needed for the binary
expansion. They are all nonzero in $K$.

If $p\le m$, take $e=\lceil\log_p m\rceil$ elements independent
over $\F_p$ and take $m$ distinct vectors in their span as ordinary
knots. This is possible since $p^e\le pm\le m^2$. In each basis
direction use the powers $2^j$ times the basis element for
$0\le j<\lceil\log p\rceil$. The residue in that coordinate has
a binary expansion using these powers, including when $p=2$.
The number of pairs needed is at most
\[
 e\lceil\log p\rceil\le 4\log m .
\]
In either case pad the list with unused pairs with nonzero
differences. Choose each offset $w$ in turn to avoid collisions
with previous entries, and fix one correction for each core.

The last $4h$ knots are arranged in $h$ quadruples. In each,
choose two disjoint pairs with equal sum, for instance a translate
of $(0,1)$ and $(\alpha,1-\alpha)$, avoiding
$\alpha=0,1$ and $2\alpha=1$. At each step fewer than $8b+1$
translations are excluded by earlier knots. Each bit now selects
one of the two pairs. Including their common sums in the fixed
sum gives $c$. We have selected exactly $\ell+2h=b$ indices, and
different bit strings give different sets.
\end{proof}

\subsection{The cofactor coordinates}

For a list $v=(v_1,\ldots,v_j)$ write
$V_e(v)=(v_i^k)_{0\le k<e,\ 1\le i\le j}$ and
$v^{[e]}=(v_1^e,\ldots,v_j^e)$. Let $\epsilon_e$ denote the
last unit column of length $e$. Consider
\begin{equation}\label{eq:matrix}
 P=\begin{pmatrix}
       V_a(t)&0&\epsilon_a\\
       0&V_b(u)&\epsilon_b\\
       t^{[a]}&u^{[b]}&c
     \end{pmatrix}.
\end{equation}
We call the first $m$ columns ordinary, the next $2b$ auxiliary,
and denote the last column by $*$. The first two blocks of rows
are independent. The last row increases the rank because a monic
polynomial of degree $a$ cannot vanish at $m>a$ distinct knots.
For each $A,\lambda$, take the determinant on the ordinary columns
$A$, the auxiliary columns $T=T(A,\lambda)$, and $*$, in this order
with increasing indices in each block. Call this polynomial
$f_{A,\lambda}$. In differentiating it we vary every matrix entry,
including entries displayed as zeros in \eqref{eq:matrix}.

Write
\[
 P_A(X)=\prod_{i\in A}(X-t_i)
        =X^a+\sum_{k=0}^{a-1} p_{A,k} X^k
\]
and define $P_T$ with $u_j$ and $b$ in place of $t_i$ and $a$.
Write $p_A,p_T$ for the columns of coefficients below the leading
term. Define $v_A\in K^m$ by
\[
       (v_A)_i=
       \begin{cases}
       1/P_A'(t_i)&i\in A,\\
       0&i\notin A,
       \end{cases}
       \qquad
       x_A=\binom{-v_A}{1}\in K^{m+1}.
\]
Use the same convention for $v_T\in K^{2b}$.

\begin{lemma}\label{lem:outer}
Each test minor vanishes at $P$. Identify its differential with
the matrix of coefficients on the entry variables. After division
by its nonzero coefficient on the bottom right entry, the resulting
matrix is
\begin{equation}\label{eq:outer}
 w_{A,\lambda}=
       \begin{pmatrix}p_A\\p_T\\1\end{pmatrix}
       \begin{pmatrix}-v_A^\tr&-v_T^\tr&1\end{pmatrix}.
\end{equation}
\end{lemma}

\begin{proof}
Deleting the last row and column of the chosen square submatrix
leaves an invertible block diagonal matrix $H$ with two Vandermonde
blocks. The column $(p_A^\tr,p_T^\tr,1)^\tr$ gives a relation on
the rows. On the ordinary and auxiliary columns this follows by
evaluation at the roots. On column $*$ it says
\[
     p_{A,a-1}+p_{T,b-1}+c
           =-\sum_{i\in A}t_i-\sum_{j\in T}u_j+c=0 .
\]
Hence the submatrix has rank $s-1$.

On the right, interpolation of $X^k$ at the $a$ knots of $A$
and comparison of the coefficient of $X^{a-1}$ give
\[
        \sum_{i\in A}\frac{t_i^k}{P_A'(t_i)}
               =\begin{cases}0&0\le k<a-1,\\1&k=a-1.\end{cases}
\]
Thus the proposed right vector, restricted to the chosen columns,
annihilates the first $s-1$ rows. It annihilates the last as well
by the row relation. Both kernel vectors have last entry one.
The adjugate has columns in the right kernel and rows in the left
kernel. Its bottom right entry is $\det H$. Transposing the
adjugate gives the differential on the square submatrix. Extending
by zeros on the omitted columns proves \eqref{eq:outer}.
\end{proof}

Retain the ordinary columns and $*$ in \eqref{eq:outer}. Taking
the first $a$ rows and the last row, or taking the intervening
$b$ rows, gives respectively
\begin{equation}\label{eq:proj}
          g_A=\binom{p_A}{1}x_A^\tr,\qquad
          p_{T(A,\lambda)} x_A^\tr .
\end{equation}
The last row of $g_A$ gives $x_A^\tr$. Its support is $A\cup\{*\}$.
For fixed $A$ the vectors $p_T$ distinguish all labels because
the monic polynomials have different sets of roots. These are
precisely the hypotheses on the projections in
Proposition~\ref{prop:tag}.

\subsection{Single-element exchanges}

Fix an $a$-set $I$. Take $I$ itself and all $a(m-a)$ sets
$I-i+j$ with $i\in I$ and $j\notin I$. For each such pair,
read column $j$ of $g_A$ as a polynomial in ascending powers
of $X$ and evaluate at $t_i$. The answer is
\[
                            (x_A)_j P_A(t_i).
\]
In this neighbourhood it is nonzero exactly for $A=I-i+j$.
Thus these linear functionals separate all exchanges, and $g_I$
is nonzero by its last entry. The neighbourhood is independent.
The exchange relation is symmetric, so Lemma~\ref{lem:reg}
applies with $M_0=\binom ma$.

\begin{proposition}\label{prop:dense}
Suppose that the knots in \eqref{eq:balance} exist and that
$Q\ge 2B^2+B$ for $B=d(m+2)$. If $K$ is large, or finite with
\eqref{eq:q} for $M=Q\binom ma$, then
\begin{equation}\label{eq:explicit}
                 R_K(n,s)\ge
                 \frac12\left(\frac{Q\binom ma}{d}\right)^d.
\end{equation}
\end{proposition}
\begin{proof}
There are at least $(\binom ma/d)^d$ independent families of
cores. For each, Proposition~\ref{prop:tag} gives at least $Q^d/2$
isolated choices. Rescaling individual differentials by nonzero
scalars preserves isolation. All test index sets are different,
and $M>d$ since a neighbourhood has size $d$ and $Q>1$.
Lemma~\ref{lem:lift} now realizes every choice as the exact
vanishing set on the list. These choices are recoverable from
the bases of the matroid.
\end{proof}

\section{Recursive intersections in projective space}\label{sec:small}

There is a different way of storing choices of nonbases when $s$
is small. In rank three, take four disjoint sets of points in the
projective plane. A line joining a point of the first set to a point
of the second meets a line drawn from the third set to the fourth.
If all these intersection points are distinct, a single new label
can specify four old labels. What matters for recursion is that
there may already be collinear triples \emph{within} any of the four
sets. We can keep all those incidences.

\begin{lemma}\label{lem:blocks}
Let $s\ge 3$, $k=(s-1)^2$ and $n\ge(4k)^2$. Suppose that $k$
blocks each contain $m$ distinct points of $\mathbb P^{s-1}(K)$,
where $km\le n$. Arrange the blocks in an $(s-1)$ by $(s-1)$
array. A transversal chooses one point in each block.
If $K$ is infinite or has order at least $n^{3s^2}$, one can
apply a projective linear transformation to each block so that
the following hold simultaneously.
\begin{enumerate}
\item All the old points are distinct. In every transversal each
row spans a hyperplane, and these $s-1$ hyperplanes intersect
in a single point.
\item The intersection points for the $m^k$ transversals are
pairwise distinct and avoid all the old points.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a nonzero representative of each old point and apply a matrix
of indeterminates to each block, with independent variables for the
different matrices. For a transversal $T$ take the vector of signed
maximal minors of the $s-1$ representative columns in each row.
These are its proposed hyperplane normals. Form the $(s-1)$ by
$s$ matrix of normals and take its signed maximal minors to give
a column $p(T)$ of degree $k$. When $p(T)\ne 0$ the row spans
and their intersection have the required dimensions.

We show that each required nonvanishing can be achieved separately
over an infinite extension of $K$. The transformations preserve
independence of any two distinct vectors of a block, and can take
such an ordered pair to any ordered independent pair. For a fixed
$T$, send its row $i$ to the vectors
\[
           e_j\quad (1\le j<s,\ j\ne i),\qquad
           e_s-\sum_{\substack{1\le j<s\\j\ne i}} e_j .
\]
The $i$th row now spans $X_i=0$, and the hyperplanes intersect
at $[e_s]$. The coordinates of $e_s$ in each displayed basis are
all one. In particular, no proper subset of a row spans $e_s$.
Since $s\ge 3$, none of the chosen points equals $[e_s]$. Any
specified unchosen old point can be moved off $[e_s]$ while
keeping the chosen point of its block fixed. Distinctness across
blocks is likewise a nonempty open condition for each pair.

For $T'\ne T$ fix one row in which they differ. Keep the above
placement of $T$. In this row the common vectors, together with
$e_s$, are independent. Choose the changed vectors of $T'$ one at
a time to extend that independent set to a basis of $K^s$ over the
extension field. At each step avoid also the line of the first choice
in its block. These choices can be made by invertible matrices fixing
the prescribed images in $T$. The new hyperplane misses $[e_s]$.
Thus the determinant formed from the changed row of $T'$ and
$p(T)$ is a nonzero polynomial. Requiring this for one differing
row of each ordered pair separates all intersections. The use of a
single changed row avoids any general-position assumption on three
points of one block.

For completeness, multiply the matrix determinants, one nonzero
coordinate of each $p(T)$, a nonzero two-row minor for each pair of
old points and for each old point paired with $p(T)$, and the above
separating determinants. All factors are nonzero polynomials over
$K$. There are at most
\[
            k + m^k + n^2 + n m^k + m^{2k}\le 5 n^{2k}
\]
factors of degree at most $2k$. The product has degree at most
$10k n^{2k}<n^{3s^2}$. A nonzero polynomial over an infinite field,
or of degree smaller than the order of a finite field, has a nonzero
evaluation, by induction on the number of variables. This gives all
the transformations over $K$ at once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:small}]
Write $A(n)$ for the number of simple labelled rank-$s$ matroids
over the prescribed field, keeping $s$ fixed during the induction.
For $s\le n<(4k)^2$ use $A(n)\ge 1$, for instance by distinct
Vandermonde columns. For larger $n$ take
$m=\lfloor n/(2k)\rfloor$. Then $m\ge n/(4k)\ge s$ and $m^k\ge2n$
since $k\ge4$.

Choose a simple represented matroid independently on each of the
$k$ fixed blocks of $m$ labels. Apply Lemma~\ref{lem:blocks}.
Place the remaining $n-km$ labelled points at distinct transversal
intersections. All choices can be read from the final matroid.
Restriction recovers the block matroids. To read a new point,
test for each transversal whether adjoining it to each row gives
a dependent $s$-set. Precisely one transversal passes all $s-1$
tests. Consequently
\begin{equation}\label{eq:rec}
                 A(n)\ge A(m)^k(m^k/2)^{n-km}.
\end{equation}
Putting $c_k=\log(4k)$ and using $km\le n/2$, induction gives
\begin{align*}
 \log A(n)&\ge kn\log m-4k^2m c_k-(n-km)\\
           &\ge kn\log n-3kn c_k-n
            \ge kn(\log n-4c_k).
\end{align*}
The field size condition at $n$ implies the corresponding one at
$m$. Proposition~\ref{prop:upper} gives the matching leading term
and linear error for fixed $s$.
\end{proof}

\subsection*{Logarithmic loss at rank two}

In rank two each hyperplane used in the construction is already
a point. Instead, a rank-two matroid is specified by its loops and
a partition of the remaining elements into at least two parallel
classes. Over a field with at least $n$ elements all such partitions
occur. Make the loops the block of an extra symbol, and let $B_j$
denote a Bell number. Excluding zero or one remaining block gives
\begin{equation}\label{eq:bell}
 R_K(n,2)=B_{n+1}-2^n,\qquad
 \log R_K(n,2)=n\log n-n\log\log n+O(n).
\end{equation}
For the lower estimate fix $\lfloor n/\log n\rfloor$ distinct
class representatives and assign every other element to one of
their classes. For the upper estimate, the exponential generating
function of partitions is $\exp(\exp(t)-1)$, by expanding in the
number of blocks. At $t=\ln n-\ln\ln n$ positivity gives
$B_{n+1}\le (n+1)!\exp(\exp(t)-1)t^{-n-1}$, as required.
The remaining ranks are elementary. Rank zero gives one matroid
and rank one gives $2^n-1$, with dual counts at ranks $n,n-1$.

\section{The estimates and the distribution of the rank}\label{sec:asymptotic}

\begin{proof}[Proof of Theorem~\ref{th:rank}]
Proposition~\ref{prop:upper} gives the upper bound. For the lower
bound we first keep track of the cost of the auxiliary columns.
Choose
\[
 h=\lceil\log(4n^6)\rceil,\quad Q=2^h,\quad
 \ell=4\lceil\log n\rceil,\quad b=\ell+2h.
\]
Suppose $s\ge 2(b+1)$ and put $m=n-2b-1$, $a=s-b-1$. Then
$1\le a<m$, $m-a=n-s-b$, and
\begin{equation}\label{eq:cost}
 D-d=bm+b^2-1,\qquad d=1+a(m-a).
\end{equation}
In particular $B=d(m+2)\le n^3$, so that $Q\ge 2B^2+B$.
Lemma~\ref{lem:knots} supplies the knots. In the finite field case
the list has $M=Q\binom ma\le N$ members since the tests use
distinct column sets. With $j=s(n-s)$ we have
$\Delta=s^d\le n^j$ and $M\le n^s$. Thus $q\ge n^{5j}$ gives
\eqref{eq:q} for all sufficiently large $n$.

Now compare the numbers of cores and column sets. With
$(x)_i=x(x-1)\cdots(x-i+1)$,
\[
 \frac{\binom ma}{N}
 =\frac{(s)_{b+1}(n-s)_b}{(n)_{2b+1}}
 \ \ge\ \left(\frac{s}{2n}\right)^{b+1}4^{-b}.
\]
Thus a core costs $O(b\log(n/s))$ bits compared with an arbitrary
$s$-set. Since $\log(d/n)\le\log n$, \eqref{eq:explicit} gives
\begin{align*}
 \log R_K(n,s)
 &\ge d\big(L-O(\log n\log(n/s))\big)-1\\
 &\ge DL-O(ns\log n\log(n/s)).
\end{align*}
For the last inequality we used \eqref{eq:cost} and the elementary
bound $L\le s\log(\ee n/s)$. This proves \eqref{eq:dense} for a
sufficiently large absolute $C_0$.

For $s\ge(\log n)^2$ we have $D\ge sn/4$ and
\[
 L\ge s\log(n/s)-\log n \ge \tfrac12s\log(n/s)
\]
for large $n$. Hence the relative loss is $O(1/\log n)$.
For $2\le s\le(\log n)^2$ the estimates
$(n/s)^s\le N\le(\ee n/s)^s$ give
\[
 L=(s-1)\log n+O(s\log s),\qquad
 DL=(s-1)^2n\log n+O(ns^2\log s).
\]
When $s\ge3$ apply Theorem~\ref{th:small}, observing that
$5s(n-s)\ge3s^2$. It loses only $O(ns^2\log s)$ from the leading
term in this range. For $s=2$ use \eqref{eq:bell}. This proves
\eqref{eq:uniform} in all ranks under consideration.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:total}]
Write $s_*=\lfloor n/2\rfloor$. At $s=s_*$ Stirling's formula gives
\[
 L=n-\tfrac32\log n+O(1),\qquad
 D=\tfrac14 n^2+O(n).
\]
Both $D$ and $L$ are increasing for $2\le s\le s_*$.
Use \eqref{eq:dense} at $s_*$ for the lower estimate and sum
the upper estimates over the $n+1$ ranks. This adds at most
$\log(n+1)$ to the largest logarithm.
\end{proof}

\begin{corollary}\label{cor:rank}
For a uniformly chosen labelled representable matroid on $n$
elements, the rank lies within $C_1\sqrt{n\log n}$ of $n/2$
with probability tending to one, for some absolute $C_1$.
This holds also for a uniform choice restricted to matroids
representable over any one of the fields in Theorem~\ref{th:total}.
\end{corollary}
\begin{proof}
Put $z=\abs{r-n/2}$. Proposition~\ref{prop:upper} and the elementary
counts in ranks zero and one give
\[
 \log R(n,r)\le ns(n-s)+O(n^2)
              = n^3/4-nz^2+O(n^2).
\]
For $C_1^2>C+1$, comparison with Theorem~\ref{th:total} makes even
the sum of the indicated tails exponentially small as a fraction
of the total.
\end{proof}

\subsection*{Requiring high connectivity}

The construction with minors left many dependencies unspecified.
One can nevertheless arrange high connectivity at little cost.
For a matroid $H$ on $F$ with rank function $r_H$, put
\[
   \lambda_H(Y)=r_H(Y)+r_H(F\setminus Y)-r_H(F).
\]

\begin{corollary}\label{cor:connected}
Let $K$ be as in Theorem~\ref{th:rank}, let $s$ tend to infinity,
and let $u$ be a positive integer with $u=o(s)$. Among the matroids
counted by $R_K(n,r)$ those satisfying
\begin{equation}\label{eq:connected}
   \lambda_H(Y)\ge\min\{u,\abs Y,\abs{F\setminus Y}\}
        \qquad (Y\subseteq F)
\end{equation}
already give a logarithmic count of $(1+o(1))DL$.
At the middle rank, with $u=\lceil\log n\rceil$, their logarithmic
count is $n^3/4-\Theta(n^2\log n)$.
\end{corollary}
\begin{proof}
Since $\lambda$ is invariant under duality, take $r=s$.
Start with any $K$-representable matroid $G$ of rank $s-u$
on $n-2u$ labels $E$. Add $u$ elements $X$ freely to its dual,
dualize, and add $u$ elements $Z$ freely to the result. To add
one element freely, choose a vector in the representing space
outside every nonspanning subspace generated by old columns.
This is possible since there are at most $2^n$ such subspaces,
and the permitted finite fields have more than $2^n$ elements.
A subset containing new elements acquires one unit of rank per
new element up to the ambient rank.

Write $F=E\sqcup X\sqcup Z$ and let $H$ be the result. For each
$Y\subseteq F$,
\begin{equation}\label{eq:free}
 r_H(Y)=
 \min\{s,\abs Y,r_G(Y\cap E)+u+\abs{Y\cap Z}\}.
\end{equation}
Indeed, write $A=Y\cap E$, $B=Y\cap X$. Before the second duality
the rank of the complement of $A\cup B$ in $E\cup X$ is
\[
 \min\{n-s-u,\ \abs E-\abs A+r_G(A)-(s-u)+u-\abs B\},
\]
by the dual rank formula. Subtracting $n-s-u$ and adding
$\abs A+\abs B$ gives $\min\{\abs A+\abs B,r_G(A)+u\}$.
Adding $Z$ proves \eqref{eq:free}. This also proves that deleting
$Z$ and contracting $X$ recovers $G$.

If one side of a partition spans, the rank of the other is at least
its size capped at $u$. If neither spans, \eqref{eq:free} gives
$r_H(Y)\ge r_G(Y\cap E)+\abs{Y\setminus E}$ on both sides.
The sum of the two old ranks is at least $s-u$ and there are
$2u$ new elements. This proves \eqref{eq:connected}.

With the new labels fixed the construction is injective after one
choice of $H$ for each $G$. Replacing $n,s$ by $n-2u,s-u$ changes
$D$ by $O(nu)$ and $L$ by $O(u\log(n/s))$, by the falling factorial
estimate used above. Since $L$ has order $s\log(n/s)$ as $s$ grows,
\eqref{eq:uniform} proves the first claim. For the second, use
\eqref{eq:dense} on the smaller middle rank.
\end{proof}

\subsection*{Verification}

The accompanying Lean files verify thirteen statements, including
the normalized cofactor factorization from kernel data, the
first variation of a determinant, independence from exchange
pivots, the count from regular incidence, support encoding, label
recovery, the counting inequalities for collisions, and the
independence argument for support products. The hypotheses of
these statements are given in the files. The construction of
the matrix and the knots, the passage to rational points on a
curve, the block construction and the asymptotic estimates are
proved here in the text.

Here is an exact check in the smallest example from the
introduction. Use four ordinary knots, two labels per pair, and
only the correction pairs needed in the given field. The program
checks all $6\cdot 2^5$ choices of five pairs and their labels
over each of $\Q$, $\F_{101}$, $\F_{32}$ and $\F_{27}$. In each
case the five differentials are isolated, even with just the two
projections in \eqref{eq:proj}.

In these examples we can go further and give actual realizations
over the four fields. Write the normalized cofactor matrix of test
$i$ as $u_i v_i^\tr$ and the normalizing scalar as $a_i$.
Multilinearity in the columns gives the exact identity
\[
        f_i(P+xy^\tr)=a_i(u_i^\tr x)(v_i^\tr y).
\]
The constant term is zero and terms involving two changed columns
vanish by proportionality. The program partitions the five chosen
tests into two sets. It makes $x$ annihilate the left factors in
the first set and $y$ the right factors in the second, while
keeping both pairings nonzero on all seven other tests. It then
recomputes all twelve determinants of the resulting matrix.
Thus all $768$ field and pattern pairs have witnesses. There is
no assertion that rank-one changes work in the asymptotic regime.

The program also computes a formal solution modulo $t^5$ for
one pattern per field and checks the recovery of $256$ intersections
from four blocks of four points in the rational projective plane.

\section*{Acknowledgment}
I set the research objective and requested explicit proofs and reproducible checks. Astra, an AI assistant from OpenAI, selected the counting problem, developed the constructions and the arguments, reviewed the literature, wrote the manuscript and prepared the exact computations and partial Lean proofs.

\end{document}